\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Cmat}{C_n} 
\newcommand{\GW}{\operatorname{GW}}
\newcommand{\GM}{\operatorname{GM}}
\newcommand{\dis}{\operatorname{dis}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Xt}[1]{\mathcal{X}_t(#1)}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title{Diffusion Geometry of Graphs and Gromov--Wasserstein Rigidity}
\author{Kingshuk Mitra}

\date{}

\begin{document}
\maketitle

\begin{abstract}
The heat kernel $H_t=e^{-tL}$ of a finite graph $G$ describes how heat spreads over
its vertices in time $t$. Comparing the heat profiles of two vertices gives the
diffusion distance $d_t$, which turns $G$ into a metric measure space. We show that
$d_t$ is a metric for every real $t$, and that the heat kernel at time $2t$ can be
recovered from the squared distances. Using these facts, we prove that the
Gromov--Wasserstein distance between the diffusion spaces of two finite graphs
vanishes, at any fixed time $t>0$, exactly when the graphs are isomorphic. For graphs
with the same number of vertices, an optimal coupling can be taken to be a vertex
bijection; this gives an explicit lower bound on the distance between non-isomorphic
graphs for every $t>0$, a linear small-time law, and an exact formula for strongly
regular graphs with equal parameters.
\end{abstract}

\section{Introduction}

The Gromov--Wasserstein (GW) distance provides a framework for comparing
metric-measure spaces that may not share a common underlying space. In
particular, the GW distance is zero precisely when the two metric-measure
spaces are isomorphic in the measure-preserving sense
\cite{Memoli2011,Sturm2006}. This characterization provides a natural
notion of equivalence for finite metric spaces and motivates the use of
GW distance in graph comparison. In the finite setting considered here,
we establish the corresponding zero-distance characterization in
Lemma~\ref{lem:gw-zero}.

A second classical connection comes from Euclidean distance geometry.
Schoenberg's \cite{Schoenberg1935} work on Euclidean distance matrices, together with the
distance-geometry results of Young and Householder \cite{YoungHouseholder1938}, establishes a
relationship between pairwise distances and inner products. In particular, if a matrix
records squared Euclidean distances, double-centering it recovers the
corresponding Gram matrix. This observation is central to classical
multidimensional scaling and provides a way to recover geometric
information from pairwise distances. A related reconstruction phenomenon
appears in spectral graph theory through resistance distance.
Introduced by Klein and Randi\'c \cite{KleinRandic}, resistance
distance is constructed from the graph Laplacian, and the associated
resistance matrix determines a connected graph up to isomorphism
\cite{ResistanceMatrix}. These results illustrate how a distance matrix
derived from a graph can retain enough information to recover its
underlying structure.

In this paper, we study the geometry induced by graph heat diffusion.
Let \(G=(V,E)\) be a finite simple graph with \(n=|V|\) vertices,
adjacency matrix \(A\) and degree matrix \(\mathrm{Deg}=\diag(d_x)\), where \(d_x\) is the degree of vertex \(x \in V\). Let the combinatorial
Laplacian be L where \(L=\mathrm{Deg}-A\). We write \(\one\in\R^n\) for the all-ones vector
and \(\Cmat=I-\tfrac1n\one\one^\top\) for the centering matrix.
Connectivity is \emph{not} assumed anywhere unless stated.

The heat kernel is defined by
\[
H_t=e^{-tL},\qquad t\in\R.
\]
Let
\(H_t(x,y)\) be the \((x,y)\) entry and
\(H_t(x,\cdot)\in\R^n\) be the row of \(H_t\) corresponding to \(x\).
We will denote the associated diffusion distance as
\[
d_t(x,y)
=
\norm{H_t(x,\cdot)-H_t(y,\cdot)}_2,
\qquad x,y\in V.
\]
Let us define the diffusion space as
\[
\Xt{G}=(V,d_t,\mu),
\]
where \(\mu(x)=1/n\) is the uniform probability measure. Let
\[
 D_t=(d_t(x,y))_{x,y\in V}
\]
be its distance matrix.  Thus, graph heat diffusion induces a
metric-measure space on the vertex set, which can be compared with the
corresponding space of another graph using the Gromov--Wasserstein
distance. For background on diffusion distance see
\cite{CoifmanLafon} and \cite[\S4.2]{MemoliACHA}.

More precisely, for finite metric-measure spaces
\(\mathcal X=(X,d_X,\mu_X)\) and
\(\mathcal Y=(Y,d_Y,\mu_Y)\), let
\(\Pi(\mu_X,\mu_Y)\) be the set of couplings, and for a $\pi\in\Pi(\mu_X,\mu_Y) $ define
\[
\dis(\pi)=
\Bigg(
\sum_{x,x'\in X}\sum_{y,y'\in Y}
|d_X(x,x')-d_Y(y,y')|^2
\,\pi(x,y)\,\pi(x',y')
\Bigg)^{1/2}.
\]
From M\'emoli \cite{Memoli2011} we have the Gromov--Wasserstein distance
\[
\GW(\mathcal X,\mathcal Y)
=
\frac12\inf_{\pi\in\Pi(\mu_X,\mu_Y)}\dis(\pi).
\]
When \(|X|=|Y|=n\) and both measures are uniform, from M\'emoli and Needham \cite{MemoliNeedham2024} we have the
Gromov--Monge distance 
\[
\GM(\mathcal X,\mathcal Y)
=
\frac12\min_{\sigma}
\Bigg(
\frac1{n^2}\sum_{x,x'}
|d_X(x,x')-d_Y(\sigma x,\sigma x')|^2
\Bigg)^{1/2},
\]
where the minimum is over bijections \(\sigma:X\to Y\).
Since permutation couplings are given by 
\[
\pi_\sigma=\frac1n\sum_x\delta_{(x,\sigma x)}
\]
then one has \(\GW\le\GM\). For two graphs $G_1$ and $G_2$, we write
\[
\GW\bigl(\Xt{G_1},\Xt{G_2}\bigr)=\GW_t(G_1,G_2)
\]
for the Gromov--Wasserstein distance between the diffusion spaces
associated with two graphs.

The relationship between Gromov--Wasserstein and Gromov--Monge
distances is particularly useful for our question. For finite
metric-measure spaces of equal cardinality equipped with uniform
measures, the two distances agree under suitable assumptions on the
network functions. In the symmetric positive-definite setting, this
phenomenon is established by M\'emoli and Needham
\cite[Proposition 3.9]{MemoliNeedham2024}. Related convexity arguments
for squared Euclidean distances appear in Vayer's thesis
\cite[Theorem 4.1.2]{Vayer}, while M\'emoli and Needham discuss
the corresponding role of conditionally negative-definite network
functions in their treatment of GW--GM comparisons
\cite[Section 2.3]{MemoliNeedham2024}. For graph heat kernels,
Chowdhury and Needham establish sparsity properties of optimal
couplings that support this type of reduction
\cite[Theorem 2]{ChowdhuryNeedham2021}. Building on these ideas, we
apply the same general convexity principle to the diffusion distance
\(d_t\) itself, using the fact that Euclidean distance is of negative
type.

Diffusion distance was introduced in the applied literature in Lafon's
thesis~\cite{Lafon2004} and Coifman--Lafon~\cite{CoifmanLafon}.
M\'emoli's spectral Gromov--Wasserstein distance~\cite{MemoliACHA}
(announced in~\cite{Memoli2009}) compares compact Riemannian manifolds
through their heat kernels at all scales at once and vanishes exactly
on isometric manifolds~\cite[Thm.~6.1]{MemoliACHA}. That paper also
uses GW between diffusion-distance spaces at a fixed scale as a
lower-bound tool~\cite[Thm.~8.2, Rem.~8.7]{MemoliACHA}, and records
that for manifolds it is not known whether vanishing at a fixed scale
forces isometry. A graph adaptation of the multiscale distance, said
to vanish exactly on isomorphic graphs, is stated without proof
in~\cite{TsitsulinSGR}. Heat-diffusion methods for graphs are pointed
to in~\cite{MemoliACHA,Memoli2009} (see~\cite{Bai2007}).

Related uses of heat kernels for comparing graphs include: the graph
diffusion distance of Hammond--Gur--Johnson~\cite{Hammond2013}; the
Diffusion Wasserstein distances of Barbe et al.~\cite{Barbe2020}, which
apply to attributed, connected graphs; GW-type distances between
networks~\cite{ChowdhuryMemoli2019}, including heat-kernel network
functions~\cite{ChowdhuryNeedham2021,MemoliNeedham2024}; the relation
of GW-type distances to the Weisfeiler--Lehman test~\cite{Chen2022};
and the spectral graph descriptor NetLSD~\cite{Tsitsulin2018}, whose
heat-kernel signatures are spectral and hence, by construction,
cannot separate Laplacian-cospectral graphs
(Corollary~\ref{cor:cospectral} shows that \(\GW_t\) can).

Theorem~\ref{thm:main} below concerns finite graphs at a single fixed
time and makes no claim about manifolds; see Remark~\ref{rem:lit}.
In particular, our result establishes a single-time characterization
using diffusion distance, in contrast with the multiscale manifold
setting discussed above.

Finally, although \(\GW_t\) is a complete graph invariant, it is not
known to yield an efficient isomorphism test: by
Corollary~\ref{cor:qap}, computing it is an instance of the quadratic
assignment problem (QAP). QAP is NP-hard in general
\cite{SahniGonzalez}, and GW between finite metric-measure spaces is
NP-hard in general (see the discussion in~\cite{Memoli2011}), but no
hardness claim is made here for the restricted instances that arise
from diffusion distances.

The rest of the paper is organised as follows. Section~\ref{sec:fundamental}
establishes the basic properties of diffusion distance: it is a metric for every
real diffusion time, including for disconnected graphs, and the heat kernel at time
$2t$ can be recovered from the squared diffusion distances at time $t$.
Section~\ref{sec:rigidity} relates Gromov--Wasserstein distance to graph isomorphism
and shows that any bijection preserving diffusion distances at a single time is a
graph isomorphism. Section~\ref{sec:separation} proves that the
Gromov--Wasserstein distance between two diffusion spaces vanishes at a fixed time
$t>0$ if and only if the graphs are isomorphic, and discusses Laplacian-cospectral
graphs and the behaviour of the distance as $t\to0$ and $t\to\infty$.
Section~\ref{sec:monge} shows that, for graphs of equal order, an optimal coupling
can be chosen to be a vertex bijection, so that the Gromov--Wasserstein and
Gromov--Monge distances coincide and computing them is an optimization over vertex
permutations. Section~\ref{sec:short} studies the short-time expansion of diffusion
distance, identifies a first-order matrix that determines the graph, and derives a
linear small-time law for the Gromov--Wasserstein distance.
Section~\ref{sec:quant} gives an explicit lower bound for non-isomorphic graphs at
every positive time, and Section~\ref{sec:srg} computes the distance exactly for
strongly regular graphs with equal parameters.


\section{Fundamental properties}\label{sec:fundamental}

\begin{proposition}\label{prop:basic}
Let $L=\sum_{k}\lambda_k u_ku_k^\top$ be an orthonormal spectral decomposition. Then for all $s,t\in\R$:
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
 \item $H_t=\sum_k e^{-t\lambda_k}u_ku_k^\top$ is symmetric positive definite, and $H_sH_t=H_{s+t}$.
 \item $H_t\one=\one$ and $\one^\top H_t=\one^\top$.
 \item For $t\ge0$ all entries of $H_t$ are non-negative; hence $H_t$ is doubly stochastic.
 \item For $t\ge0$ and all $x,y$: $d_t(x,y)\le\sqrt2$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) is the spectral theorem.

(ii) Since $L\one=0$, we have
\[
H_t\one=e^{-tL}\one=\one.
\]
Symmetry gives $\one^\top H_t=\one^\top$.

(iii) Choose $c\ge\max_x d_x$. Then $M=cI-L$ has non-negative entries, so
\[
e^{-tL}=e^{-tc}e^{tM}
=e^{-tc}\sum_k\frac{t^kM^k}{k!}\ge0
\]
for $t\ge0$.

(iv) Rows $p=H_t(x,\cdot)$, $q=H_t(y,\cdot)$ are probability vectors, so $\norm p_2\le\norm p_1=1$, likewise for $q$, and $\ip pq\ge0$.
Hence
\[
\norm{p-q}_2^2
=\norm p^2+\norm q^2-2\ip pq
\le2.
\]
\end{proof}

A related metric result for manifolds appears in
\cite[Prop.~4.1]{MemoliACHA}.

\begin{lemma}\label{thm:metric}
For every finite simple graph $G$ (connected or not) and every $t\in\R$, $d_t$ is a metric on $V$.
\end{lemma}
\begin{proof}
Symmetry, non-negativity and the triangle inequality are inherited from the Euclidean norm of the rows.
If $d_t(x,y)=0$ then rows $x$ and $y$ of $H_t$ coincide. But $H_t$ is invertible (its eigenvalues $e^{-t\lambda_k}$ are positive; equivalently
$\det e^{-tL}=e^{-t\tr L}\neq0$), so its rows are linearly independent and $x=y$.
\end{proof}

\begin{remark}
For connected $G$, $d_t(x,y)\to0$ for every $x,y\in V$ as $t\to\infty$. Thus, the metric degenerates in the large-time limit.
\end{remark}

\begin{lemma}\label{lem:dist-kernel}
For all $x,y\in V$ and $t\in\R$,
\[
 d_t(x,y)^2=H_{2t}(x,x)+H_{2t}(y,y)-2H_{2t}(x,y).
\]
\end{lemma}
\begin{proof}
$\ip{H_t(x,\cdot)}{H_t(y,\cdot)}
=(H_tH_t^\top)(x,y)
=(H_t^2)(x,y)
=H_{2t}(x,y)$ by symmetry and Proposition~\ref{prop:basic}(i).
Expand $\norm{p-q}^2=\ip pp+\ip qq-2\ip pq$.
\end{proof}

\begin{lemma}\label{thm:recon}
Let $D^{(2)}_t=(d_t(x,y)^2)_{x,y}$. Then for every $t\in\R$,
\[
 H_{2t}
=-\tfrac12\,\Cmat\,D^{(2)}_t\,\Cmat
+\tfrac1n\one\one^\top.
\]
\end{lemma}
\begin{proof}
Put $K=H_{2t}$ and $\mathbf k=\diag(K)$. By Lemma~\ref{lem:dist-kernel},
\[
D^{(2)}_t=\mathbf k\one^\top+\one\mathbf k^\top-2K.
\]
Since $\Cmat\one=0$ and $\one^\top\Cmat=0$, we get
\[
\Cmat D^{(2)}_t\Cmat=-2\,\Cmat K\Cmat.
\]
Because $K\one=\one$, $\one^\top K=\one^\top$ and $\one^\top K\one=n$,
\[
\begin{aligned}
\Cmat K\Cmat
&=K-\tfrac1n\one\one^\top K
-\tfrac1nK\one\one^\top
+\tfrac1{n^2}\one\one^\top K\one\one^\top\\
&=K-\tfrac1n\one\one^\top.
\end{aligned}
\]
Combining these identities gives the desired formula.
\end{proof}

\begin{remark}
The reconstruction formula recovers $H_{2t}$, not $H_t$. The additive term
$\frac1n\one\one^\top$ accounts for the heat-kernel structure
$H_{2t}\one=\one$.
\end{remark}

\section{Gromov--Wasserstein rigidity}\label{sec:rigidity}

\begin{lemma}\label{lem:gw-zero}
Let $\mathcal X,\mathcal Y$ be finite metric measure spaces whose measures have full support.
If $\GW(\mathcal X,\mathcal Y)=0$, then there is a bijection $\varphi:X\to Y$ with
$d_Y(\varphi x,\varphi x')=d_X(x,x')$ for all $x,x'$ and $\mu_Y(\varphi x)=\mu_X(x)$ for all $x$.
In particular $|X|=|Y|$ when the measures are uniform, so if $|X|\ne|Y|$ then $\GW>0$.
\end{lemma}
\begin{proof}
$\Pi(\mu_X,\mu_Y)$ is a compact polytope and $\dis$ is continuous, so the infimum is attained by some $\pi$ with $\dis(\pi)=0$.
Hence $d_X(x,x')=d_Y(y,y')$ whenever $\pi(x,y)\pi(x',y')>0$.

\emph{Uniqueness of partners.} If $\pi(x,y)>0$ and $\pi(x',y)>0$, take $y'=y$: then $d_X(x,x')=d_Y(y,y)=0$, so $x=x'$.
Symmetrically, $\pi(x,y)>0$ and $\pi(x,y')>0$ imply $y=y'$.

\emph{Existence of partners.} Full support gives $\sum_y\pi(x,y)=\mu_X(x)>0$ for every $x$ and $\sum_x\pi(x,y)=\mu_Y(y)>0$ for every $y$.

So $\operatorname{supp}\pi$ is the graph of a bijection $\varphi$. The row of $\pi$ at $x$ has the single non-zero entry $\pi(x,\varphi x)$, which equals
$\mu_X(x)$ (row marginal) and also $\mu_Y(\varphi x)$ (column marginal). This gives measure preservation, $|X|=|Y|$ for uniform measures, and distance preservation on $\operatorname{supp}\pi$.
\end{proof}

\begin{remark}
Let $X=\{a\}$, $Y=\{a,b\}$ with $d_Y(a,b)=1$, $\mu_Y=\delta_a$. Then $\GW=0$ but there is no bijection.
\end{remark}

\begin{theorem}\label{thm:rigidity}
Let $G,H$ be finite simple graphs on $n$ vertices. Suppose that for some $t\in\R\setminus\{0\}$ there is a bijection $\varphi:V_G\to V_H$ with
$d^G_t(x,y)=d^H_t(\varphi x,\varphi y)$ for all $x,y$. Then $\varphi$ is a graph isomorphism.
\end{theorem}
\begin{proof}
Let $P$ be the permutation matrix with $P_{xz}=1$ iff $z=\varphi(x)$, so $(PMP^\top)_{xy}=M_{\varphi x,\varphi y}$ for any $M$ indexed by $V_H$.
The hypothesis reads $D^{(2),G}_t=PD^{(2),H}_tP^\top$. Since $P\one=\one$ we have $P\Cmat P^\top=\Cmat$ and $P\one\one^\top P^\top=\one\one^\top$.
Lemma~\ref{thm:recon} applied to both graphs gives $H_{2t}(G)=P\,H_{2t}(H)\,P^\top$.
Both sides are symmetric positive definite with $\log H_{2t}(G)=-2tL_G$ (functional calculus on real eigenvalues), and the functional calculus commutes with
orthogonal conjugation, so $-2tL_G=-2t\,PL_HP^\top$. Dividing by $-2t\neq0$: $L_G=PL_HP^\top$.
Off-diagonal entries give $a^G_{xy}=-L_G(x,y)=-L_H(\varphi x,\varphi y)=a^H_{\varphi x,\varphi y}$.
\end{proof}

\section{Separation of non-isomorphic graphs}\label{sec:separation}

\begin{theorem}\label{thm:main}
For finite simple graphs $G,H$ (any orders) and every $t\in(0,\infty)$,
\[
 \GW\big(\Xt{G},\Xt{H}\big)=0\iff G\cong H .
\]
Equivalently, if $G\not\cong H$ then $\GW(\Xt G,\Xt H)>0$ for every finite $t>0$.
\end{theorem}
\begin{proof}
($\Rightarrow$) By Lemma~\ref{lem:gw-zero} there is a bijection $\varphi$ preserving $d_t$ (so $|V_G|=|V_H|$). Theorem~\ref{thm:rigidity} gives $G\cong H$.
($\Leftarrow$) If $\varphi$ is an isomorphism then $L_G=PL_HP^\top$, hence $H_t(G)=PH_t(H)P^\top$ and $d^G_t(x,y)=d^H_t(\varphi x,\varphi y)$; the coupling
$\pi(x,\varphi x)=1/n$ has zero distortion.
\end{proof}

\begin{remark}\label{rem:lit}
M\'emoli's spectral GW distance~\cite{MemoliACHA} is a multiscale object (supremum over all $t$, then infimum over couplings) for compact Riemannian manifolds; its vanishing characterizes isometry via Varadhan's lemma as $t\to0$~\cite[Thm.~6.1]{MemoliACHA}. A graph adaptation, said to vanish exactly on isomorphic graphs, is stated without proof in~\cite{TsitsulinSGR}.
GW between diffusion spaces at a \emph{fixed} scale is considered in~\cite[Thm.~8.2, Rem.~8.7]{MemoliACHA}, where it is stated that, for manifolds, it is not known whether vanishing at a fixed scale implies isometry. As described there, the fixed-time heat-kernel embedding of B\'erard--Besson--Gallot~\cite{BBG1994} gives a genuine metric when eigenbases are matched by correspondences, while the corresponding basis-free question is listed as unknown~\cite[\S9, Rem.~9.1]{MemoliACHA}; 
Theorem~\ref{thm:main} concerns finite graphs only and says nothing about manifolds. Its proof is finite-dimensional linear algebra (invertibility of $H_t$, double centering, the matrix logarithm).
For the heat kernel $H_t$ itself, taken as the network function, a single-time statement for graphs can also be obtained from~\cite[Prop.~3.9]{MemoliNeedham2024} together with the logarithm step of Theorem~\ref{thm:rigidity}. 
Finally, the proof of Lemma~\ref{lem:gw-zero} uses only that the distortion vanishes on the support of an optimal coupling, so Theorem~\ref{thm:main} holds verbatim for $\GW_p$ with any $p\in[1,\infty)$, and also for $p=\infty$ (for finite spaces only the support of the coupling matters, so the infimum is attained). The results of later sections use $p=2$ essentially.
\end{remark}

\begin{corollary}\label{cor:cospectral}
If $G\not\cong H$ have the same Laplacian spectrum, then $\GW(\Xt G,\Xt H)>0$ for every $t>0$, although
$\tr H_s(G)=\tr H_s(H)$ for all $s$.
\end{corollary}
\begin{proof}
Since $G\not\cong H$, Theorem~\ref{thm:main} gives
\[
\GW(\Xt G,\Xt H)>0
\]
for every $t>0$.

Moreover, since $G$ and $H$ have the same Laplacian spectrum,
their Laplacian eigenvalues (counted with multiplicity) agree.
Consequently, for every $s\in\R$,
\[
\tr H_s(G)
=\sum_{k=1}^n e^{-s\lambda_k(G)}
=\sum_{k=1}^n e^{-s\lambda_k(H)}
=\tr H_s(H).
\]
Such non-isomorphic Laplacian-cospectral pairs exist;
see~\cite{vanDamHaemers}.
\end{proof}

\begin{remark}
Theorem~\ref{thm:main} does not need equal edge counts or cospectrality; graphs with different numbers of edges are simply a special case of $G\not\cong H$.
Graphs of different orders are covered by Lemma~\ref{lem:gw-zero}.
\end{remark}

\begin{proposition}\label{prop:limits}
\begin{enumerate}\renewcommand{\labelenumi}{(\alph{enumi})}
 \item If $G,H$ are connected (any orders), then $\GW(\Xt G,\Xt H)\to0$ as $t\to\infty$.
 \item If $|V_G|=|V_H|=n$ (connectedness not needed), then $\GW(\Xt G,\Xt H)\to0$ as $t\to0^+$.
\end{enumerate}
Consequently, for connected graphs of the same order, $\inf_{t>0}\GW(\Xt G,\Xt H)=0$ even when $G\not\cong H$.
\end{proposition}
\begin{proof}
(a) For connected $G$, $0$ is a simple eigenvalue, so $H_t\to\frac1n\one\one^\top$ and $\operatorname{diam}\Xt G\to0$. For any coupling,
$|d_X-d_Y|\le\max(\operatorname{diam}\Xt G,\operatorname{diam}\Xt H)$, so $\GW\le\tfrac12\max(\operatorname{diam}\Xt G,\operatorname{diam}\Xt H)\to0$.
(b) By Theorem~\ref{thm:short} below, $d_t(x,y)\to\sqrt2$ uniformly for $x\neq y$ in both graphs, while $d_t(x,x)=0$. For any bijection $\sigma$,
$\max_{x,y}|d^G_t(x,y)-d^H_t(\sigma x,\sigma y)|\to0$, hence $\GW\le\GM\to0$.
\end{proof}

\begin{proposition}\label{prop:orders}
If $|V_G|=n\ne m=|V_H|$, then $\liminf_{t\to0^+}\GW(\Xt G,\Xt H)>0$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:short} there is $C$ with $|d_t(x,x')-\sqrt2|\le Ct$ for all $x\ne x'$ in both graphs and $0<t\le1$. Let $\Delta_k$ be the $k$-point space with $d(x,x')=1$ for $x\ne x'$ and the uniform measure.
For any coupling $\pi$, the entrywise difference between $d^G_t(x,x')-d^H_t(y,y')$ and $\sqrt2\,(d_{\Delta_n}(x,x')-d_{\Delta_m}(y,y'))$ is at most $2Ct$ (diagonal entries coincide), so by the triangle inequality in $L^2(\pi\otimes\pi)$,
$\dis_t(\pi)\ge\sqrt2\,\dis_{\Delta_n,\Delta_m}(\pi)-2Ct$. Taking infima, $\GW(\Xt G,\Xt H)\ge\sqrt2\,\GW(\Delta_n,\Delta_m)-Ct$, and $\GW(\Delta_n,\Delta_m)>0$ by Lemma~\ref{lem:gw-zero} since $n\ne m$.
 \end{proof}

\section{Existence of optimal bijective couplings}\label{sec:monge}

\begin{lemma}[$d_t$ is of negative type; cf.~\cite{Schoenberg1937,Schoenberg1938}]\label{lem:negtype}
Let $G$ be any finite simple graph and $t\in\R$. Then $x^\top D_t\,x\le0$ for every $x\in\R^n$ with $\one^\top x=0$; equivalently, $\Cmat D_t\Cmat\preceq0$.
\end{lemma}
\begin{proof}
Let $p_i=H_t(i,\cdot)\in\R^n$, so $d_t(i,j)=\norm{p_i-p_j}$. For $a\ge0$,
\[
 a=\frac1{2\sqrt\pi}\int_0^\infty\big(1-e^{-sa^2}\big)\,s^{-3/2}\,ds
\]
(integrate by parts: $\int_0^\infty(1-e^{-sa^2})s^{-3/2}ds=2a^2\int_0^\infty s^{-1/2}e^{-sa^2}ds=2\sqrt\pi\,a$).
Hence for $x\perp\one$, since $x^\top\one\one^\top x=0$,
\[
 x^\top D_tx=-\frac1{2\sqrt\pi}\int_0^\infty x^\top\Gamma_s x\;s^{-3/2}\,ds,\qquad(\Gamma_s)_{ij}=e^{-s\norm{p_i-p_j}^2}.
\]
Each $\Gamma_s$ is positive semidefinite: \\$e^{-s\norm{p_i-p_j}^2}=e^{-s\norm{p_i}^2}e^{-s\norm{p_j}^2}\sum_{k\ge0}\frac{(2s)^k}{k!}\ip{p_i}{p_j}^k$, and each $(\ip{p_i}{p_j}^k)_{ij}$ is positive semidefinite by the Schur product theorem~\cite[\S7.5]{HornJohnson}.
So $x^\top D_tx\le0$. Finally $\Cmat y\perp\one$ for every $y$, so $\Cmat D_t\Cmat\preceq0$.
\end{proof}

\begin{theorem}\label{thm:gwgm}
Let $G,H$ be graphs on the same number $n$ of vertices and $t\in\R$. Then there is a bijection $\sigma:V_G\to V_H$ whose permutation coupling is optimal for $\GW$; i.e.
\[
 \GW\big(\Xt G,\Xt H\big)=\GM\big(\Xt G,\Xt H\big)=\frac1{2n}\min_{\sigma}\norm{D^G_t-P_\sigma D^H_tP_\sigma^\top}_F .
\]
\end{theorem}
\begin{proof}
Couplings of the two uniform measures are exactly $\pi=S/n$ with $S$ doubly stochastic. Write $D_G=D^G_t$, $D_H=D^H_t$. Since $\sum_{y,y'}S_{xy}S_{x'y'}=1$ and $\sum_{x,x'}S_{xy}S_{x'y'}=1$,
\[
 n^2\dis(\pi)^2=\norm{D_G}_F^2+\norm{D_H}_F^2-2f(S),\qquad f(S)=\tr(D_GSD_HS^\top)=\ip{S}{D_GSD_H}.
\]
So minimizing $\dis$ means maximizing $f$ over the Birkhoff polytope $\mathcal B_n$. Let $\mathcal A=\{S:S\one=\one,\ S^\top\one=\one\}$. For $S,S+W\in\mathcal A$ we have $W\one=0=W^\top\one$, i.e.\ $W=\Cmat W\Cmat$, and
\[
 f(S+W)=f(S)+2\ip{W}{D_GSD_H}+\ip{W}{D_GWD_H}.
\]
Using $W=\Cmat W\Cmat$ and cyclicity of the trace, $\ip{W}{D_GWD_H}=\ip{W}{\tilde D_GW\tilde D_H}$ with $\tilde D=\Cmat D\Cmat$. By Lemma~\ref{lem:negtype}, $\tilde D_G=-R_GR_G^\top$, $\tilde D_H=-R_HR_H^\top$ for some matrices $R_G,R_H$, so
\[
 \ip{W}{D_GWD_H}=\ip{W}{R_GR_G^\top WR_HR_H^\top}=\norm{R_G^\top WR_H}_F^2\ge0 .
\]
Hence $f$ is convex on the affine space $\mathcal A\supset\mathcal B_n$. A convex function on a polytope attains its maximum at a vertex; by the Birkhoff--von Neumann theorem~\cite{Birkhoff1946,HornJohnson} the vertices of $\mathcal B_n$ are the permutation matrices. So the optimum is attained at some $P_\sigma$, which gives $\GW=\GM$, and the displayed formula is the definition of $\GM$.
\end{proof}

\begin{corollary}\label{cor:qap}
For graphs of equal order, computing $\GW(\Xt G,\Xt H)$ is an instance of the quadratic assignment problem $\min_\sigma\norm{D^G_t-P_\sigma D^H_tP_\sigma^\top}_F$. (QAP is NP-hard in general; no hardness claim is made for this restricted family of instances.)
\end{corollary}

\begin{remark}
The argument uses: uniform measures, equal cardinalities, exponent $p=2$, and that the network function is symmetric of negative type. It does not apply to $p\ne2$, to non-uniform measures, or to $|V_G|\ne|V_H|$
(where no measure-preserving bijection exists). The heat kernel $H_{2t}$ itself, being positive definite, is covered by~\cite[Prop.~3.9]{MemoliNeedham2024}; Theorem~\ref{thm:gwgm} treats the distance $d_t$.
\end{remark}

\section{Short-time behaviour}\label{sec:short}

For $x\ne y$ write $\Phi_{xy}=d_x+d_y+2a_{xy}$ (and $\Phi_{xx}:=0$), and let $\nu_{xy}$ be the number of common neighbours of $x$ and $y$.

\begin{theorem}\label{thm:short}
For distinct $x,y\in V$, as $t\to0$,
\[
 d_t(x,y)^2=2-2t\,\Phi_{xy}+2t^2\,Q_{xy}+O(t^3),
\]
\[
 Q_{xy}=d_x^2+d_x+d_y^2+d_y+2a_{xy}(d_x+d_y)-2\nu_{xy}.
\]
Consequently $d_t(x,y)=\sqrt2\,\big(1-\tfrac t2\Phi_{xy}+O(t^2)\big)$ and $d_t(x,y)\to\sqrt2$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:dist-kernel} and $H_{2t}=I-2tL+2t^2L^2+O(t^3)$ (finite matrices, so the remainder is uniform in $x,y$):
$H_{2t}(x,x)=1-2td_x+2t^2(L^2)_{xx}+O(t^3)$ and, for $x\ne y$, $H_{2t}(x,y)=2t\,a_{xy}+2t^2(L^2)_{xy}+O(t^3)$ since $L_{xy}=-a_{xy}$.
Moreover $(L^2)_{xx}=d_x^2+d_x$ and
$(L^2)_{xy}=L_{xx}L_{xy}+L_{xy}L_{yy}+\sum_{z\ne x,y}a_{xz}a_{zy}=-a_{xy}(d_x+d_y)+\nu_{xy}$.
Substitute into Lemma~\ref{lem:dist-kernel}; the square root follows from $\sqrt{1-u}=1-u/2+O(u^2)$.
\end{proof}

\begin{remark}
For $K_2$: $d_t^2=2e^{-4t}=2-8t+16t^2-\cdots$, matching $\Phi=4$, $Q=8$.
For the endpoints of $P_3$: $d_t^2=2-4t+4t^2+\cdots$, matching $\Phi=2$, $\nu=1$, $Q=2$.
\end{remark}

\begin{corollary}\label{cor:local}
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
 \item $d_t(x,y)\to\sqrt2$ for all $x\ne y$, and the first-order correction depends only on $d_x+d_y+2a_{xy}$.
 \item If $d_y=d_{y'}$, $a_{xy}=1$ and $a_{xy'}=0$, then $d_t(x,y)<d_t(x,y')$ for all sufficiently small $t>0$.
 \item Without the degree condition, adjacency does \emph{not} imply smaller small-time distance.
    Example: vertices $x,y,y',z_1,\dots,z_4$ with edges $xy$, $xz_1$, $y'z_1,y'z_2,y'z_3,y'z_4$.
    Then $\Phi_{xy}=2+1+2=5<6=2+4+0=\Phi_{xy'}$, so $d_t(x,y')<d_t(x,y)$ for small $t$ although $x\sim y$ and $x\not\sim y'$.
\end{enumerate}
\end{corollary}

\begin{proposition}[The first-order matrix determines the graph]\label{prop:firstorder}
Let $n\ge2$ and $\Phi=(\Phi_{xy})_{x\ne y}$. Then $m=|E|$, all degrees and all adjacencies are recovered from $\Phi$ by
\[
 R_x=\sum_{y\ne x}\Phi_{xy}=n\,d_x+2m,\qquad m=\frac{1}{4n}\sum_xR_x,\qquad d_x=\frac{R_x-2m}{n},\qquad a_{xy}=\frac{\Phi_{xy}-d_x-d_y}2.
\]
Hence, for graphs $G,H$ on $n$ vertices, a bijection $\sigma$ with $\Phi^G_{xy}=\Phi^H_{\sigma x\sigma y}$ for all $x\neq y$ is a graph isomorphism.
\end{proposition}
\begin{proof}
$\sum_{y\ne x}(d_x+d_y+2a_{xy})=(n-1)d_x+(2m-d_x)+2d_x=nd_x+2m$. Summing over $x$ gives $4mn$. The formulas are equivariant under relabelling.
\end{proof}

\begin{theorem}\label{thm:asym}
Let $G\not\cong H$ have the same order $n$. Then, as $t\to0^+$,
\[
 \GW\big(\Xt G,\Xt H\big)=c(G,H)\,t+O(t^2),\qquad
 c(G,H)=\frac1{2\sqrt2\,n}\min_{\sigma}\norm{\Phi^G-P_\sigma\Phi^HP_\sigma^\top}_F>0 ,
\]
with $\Phi$ extended by $\Phi_{xx}=0$. 
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:short}, entrywise $D^G_t=\sqrt2(\one\one^\top-I)-\tfrac t{\sqrt2}\Phi^G+O(t^2)$, and likewise for $H$. For any permutation matrix $P$, $P(\one\one^\top-I)P^\top=\one\one^\top-I$, so
$\norm{D^G_t-PD^H_tP^\top}_F=\tfrac t{\sqrt2}\norm{\Phi^G-P\Phi^HP^\top}_F+O(t^2)$ (Minkowski inequality; finitely many $P$, so the minimum over $P$ is also within $O(t^2)$).
Apply Theorem~\ref{thm:gwgm}. Positivity: if the minimum were $0$, some $\sigma$ would satisfy $\Phi^G=P_\sigma\Phi^HP_\sigma^\top$ and Proposition~\ref{prop:firstorder} would give $G\cong H$.
\end{proof}

\section{Quantitative stability}\label{sec:quant}

Let $\Lambda=\max(\lambda_{\max}(L_G),\lambda_{\max}(L_H))$. Then $\Lambda\le n$: with $\bar G$ the complement graph, $L_G+L_{\bar G}=nI-\one\one^\top$ and $L_{\bar G}\succeq0$, so on $\one^\perp$ the eigenvalues of $L_G$ equal $n$ minus those of $L_{\bar G}$, hence are at most $n$ (and $L_G\one=0$).

\begin{lemma}\label{lem:log}
If $A,B$ are symmetric positive definite with all eigenvalues $\ge\ell>0$, then $\norm{\log A-\log B}_F\le\ell^{-1}\norm{A-B}_F$.
\end{lemma}
\begin{proof}
Set $A_s=(1-s)B+sA$, which is positive definite with eigenvalues $\ge\ell$. In an eigenbasis of $A_s$ with eigenvalues $a_i$, the Fr\'echet derivative of $\log$ at $A_s$ acts on a symmetric $E$
by $E_{ij}\mapsto E_{ij}\,\frac{\log a_i-\log a_j}{a_i-a_j}$, and the divided difference lies in $(0,1/\ell]$ (mean value theorem; it equals $1/a_i$ if $a_i=a_j$).
So $\norm{D\log(A_s)[E]}_F\le\ell^{-1}\norm E_F$. Integrate over $s\in[0,1]$ with $E=A-B$.
\end{proof}

\begin{proposition}\label{prop:stability}
Let $G\not\cong H$ have $n$ vertices and let $t>0$. For every bijection $\sigma$ with permutation matrix $P$,
\[
 \norm{D^G_t-PD^H_tP^\top}_F\;\ge\;2t\,e^{-2t\Lambda}.
\]
\end{proposition}
\begin{proof}
Put $\Delta d=D^G_t-PD^H_tP^\top$, let $q=d^2$ entrywise, $\Delta q=D^{(2),G}_t-PD^{(2),H}_tP^\top$, $K_G=H_{2t}(G)$, $K'=PH_{2t}(H)P^\top$, $\Delta K=K_G-K'$.

(a) Since $d\le\sqrt2$ (Proposition~\ref{prop:basic}(iv)), $|q-q'|=|d-d'|(d+d')\le2\sqrt2|d-d'|$ pointwise, so $\norm{\Delta d}_F^2\ge\tfrac18\norm{\Delta q}_F^2$.

(b) By Lemma~\ref{lem:dist-kernel}, $\Delta q=a\one^\top+\one a^\top-2\Delta K$ with $a=\diag(\Delta K)$. Since $\Delta K\one=0$ and $\one^\top\Delta K=0$, the cross terms vanish: $\norm{\Delta q}_F^2=\norm{a\one^\top+\one a^\top}_F^2+4\norm{\Delta K}_F^2\ge4\norm{\Delta K}_F^2$.

(c) $K_G$ and $K'$ have eigenvalues $\ge e^{-2t\Lambda}$, and $\log K_G=-2tL_G$, $\log K'=-2tPL_HP^\top$. By Lemma~\ref{lem:log},
$\norm{\Delta K}_F\ge e^{-2t\Lambda}\cdot2t\,\norm{L_G-PL_HP^\top}_F$. Since $G\not\cong H$, $A_G$ and $PA_HP^\top$ differ at some pair $\{x,y\}$, so $L_G-PL_HP^\top$ has two entries of absolute value $1$ and $\norm{\cdot}_F\ge\sqrt2$. Thus $\norm{\Delta K}_F^2\ge8t^2e^{-4t\Lambda}$.

Combining, $\norm{\Delta d}_F^2\ge\tfrac18\cdot4\cdot8t^2e^{-4t\Lambda}=4t^2e^{-4t\Lambda}$.
\end{proof}

\begin{theorem}\label{thm:gwlower}
Let $G\not\cong H$ have the same order $n$. For every $t>0$,
\[
 \GW\big(\Xt G,\Xt H\big)\;\ge\;\frac{t\,e^{-2t\Lambda}}{n}.
\]
At $t=1/(2\Lambda)$ this is $\frac1{2e\Lambda n}\ge\frac1{2e\,n^2}$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:gwgm}, $\GW=\GM=\frac1{2n}\min_\sigma\norm{D^G_t-P_\sigma D^H_tP_\sigma^\top}_F$; apply Proposition~\ref{prop:stability}.
\end{proof}

\begin{corollary}
For $G\not\cong H$ of order $n$ and every bijection $\sigma$, $\max_{x,y}|d^G_t(x,y)-d^H_t(\sigma x,\sigma y)|\ge2t\,e^{-2t\Lambda}/n$.
\end{corollary}
\begin{proof}
$\norm{\Delta d}_F\le n\max|\Delta d|$.
\end{proof}

\begin{remark}[Consistency with the small-time law]
Dividing Theorem~\ref{thm:gwlower} by $t$ and letting $t\to0$ in Theorem~\ref{thm:asym} gives $\min_\sigma\norm{\Phi^G-P_\sigma\Phi^HP_\sigma^\top}_F\ge2\sqrt2$ for all non-isomorphic $G,H$ of equal order.
\end{remark}

\section{Strongly regular graphs}\label{sec:srg}

Let $G$ be a primitive strongly regular graph with parameters $(n,k,\lambda,\mu)$ and adjacency eigenvalues $k>r>s$ ($r,s$ on $\one^\perp$; $G$ is connected and $s<0$). The numbers $k,r,s$ are determined by $(n,k,\lambda,\mu)$ (standard facts on strongly regular graphs; see~\cite{BrouwerHaemers}). Set
\[
 \alpha_t=\frac{r\,e^{-2t(k-s)}-s\,e^{-2t(k-r)}}{r-s},\qquad
 \beta_t=\frac{e^{-2t(k-r)}-e^{-2t(k-s)}}{r-s}>0 .
\]

\begin{proposition}\label{prop:srg}
For $x\ne y$, $d_t(x,y)^2=2(\alpha_t-\beta_t a_{xy})$. Setting $b_t=\sqrt{2\alpha_t}$, $g_t=\sqrt{2(\alpha_t-\beta_t)}$ and $m_t=b_t-g_t>0$,
\[
 D_t=b_t\,(\one\one^\top-I)-m_t\,A\quad\text{as matrices (zero diagonal).}
\]
\end{proposition}
\begin{proof}
The spectral projections of $A$ are $E_r=\frac{A-sI-\frac{k-s}n\one\one^\top}{r-s}$, $E_s=\frac{rI-A+\frac{k-r}n\one\one^\top}{r-s}$ and $E_0=\frac1n\one\one^\top$, and
$H_{2t}=E_0+e^{-2t(k-r)}E_r+e^{-2t(k-s)}E_s=\alpha_tI+\beta_tA+\gamma_t\one\one^\top$ for some scalar $\gamma_t$.
Then $H_{2t}(x,x)=\alpha_t+\gamma_t$ and $H_{2t}(x,y)=\beta_ta_{xy}+\gamma_t$ for $x\ne y$, and $\gamma_t$ cancels in Lemma~\ref{lem:dist-kernel}.
$\beta_t>0$ because $k-r<k-s$ and $r>s$; hence $g_t<b_t$, and $g_t\ge0$ (adjacent distinct vertices have positive distance), so $m_t>0$.
\end{proof}

\begin{theorem}\label{thm:srgcurve}
Let $G,H$ be strongly regular with the same parameters $(n,k,\lambda,\mu)$. Then for \emph{all} $t>0$
\[
 \GW(\Xt G,\Xt H)=\GM(\Xt G,\Xt H)=m_t\,\kappa(G,H),\qquad
 \kappa(G,H)=\frac1{2n}\min_\sigma\norm{A_G-P_\sigma A_HP_\sigma^\top}_F ,
\]
where $m_t$ depends only on $(n,k,r,s)$ and $\kappa$ is independent of $t$; $\kappa(G,H)>0$ iff $G\not\cong H$.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:srg}, $D^G_t-P D^H_tP^\top=-m_t(A_G-PA_HP^\top)$, since the $b_t(\one\one^\top-I)$ parts cancel. Apply Theorem~\ref{thm:gwgm}.
\end{proof}

\begin{corollary}
All pairs of strongly regular graphs with the same parameters have the same normalized curve $t\mapsto\GW_t/m_t\equiv\kappa$; in particular all such pairs attain their maximum $\GW_t$ at the same time $t^\ast=\arg\max_t m_t$, which depends only on $(n,k,r,s)$.
\end{corollary}

\begin{remark}
\begin{enumerate}\renewcommand{\labelenumi}{(\roman{enumi})}
 \item As $t\to0$: $b_t=\sqrt2(1-kt)+O(t^2)$ and $g_t=\sqrt2(1-(k+1)t)+O(t^2)$ (from Theorem~\ref{thm:short} with $\Phi=2k$ and $2k+2$), so $m_t=\sqrt2\,t+O(t^2)$.
 \item As $t\to\infty$: with $u=e^{-2t(r-s)}$, $\alpha_t/\beta_t=(ru-s)/(1-u)\to-s$, hence $m_t/b_t\to1-\sqrt{1+1/s}$, and $b_t\sim\sqrt{2|s|/(r-s)}\,e^{-t(k-r)}$. For $s=-2$ the limit ratio is $1-1/\sqrt2\approx0.293$.
\end{enumerate}
\end{remark}

\begin{remark}[Late-time scaling for general connected graphs (heuristic)]\label{rem:late}
$d_t$ decays like $e^{-t\lambda_2}$ times the Euclidean distance in the Fiedler-eigenspace embedding. If this is made precise, $e^{t\lambda_2}\GW_t$ should converge, for equal $\lambda_2$, to the $\GW$ distance between the limiting (possibly pseudo-metric) embedding spaces. (Not proved here)
\end{remark}


\section*{Acknowledgments}
The author would like to thank Dr. Arindam Roy of the Department of Mathematics and Statistics at the University of North Carolina at Charlotte for his mentorship throughout this research.



\begin{thebibliography}{99}

\bibitem{Bai2007} X.~Bai, Heat kernel analysis on graphs, Ph.D.\ thesis, University of York, 2007.

\bibitem{Barbe2020} A.~Barbe, M.~Sebban, P.~Gon\c{c}alves, P.~Borgnat, R.~Gribonval, Graph diffusion Wasserstein distances, in \emph{Machine Learning and Knowledge Discovery in Databases (ECML PKDD 2020), Part II}, Lecture Notes in Computer Science \textbf{12458}, Springer, 2021, 577--592.

\bibitem{BBG1994} P.~B\'erard, G.~Besson, S.~Gallot, Embedding Riemannian manifolds by their heat kernel, \emph{Geom.\ Funct.\ Anal.} \textbf{4} (1994), no.~4, 373--398.


\bibitem{Birkhoff1946} G.~Birkhoff, Tres observaciones sobre el algebra lineal, \emph{Univ.\ Nac.\ Tucum\'an Rev.\ Ser.\ A} \textbf{5} (1946), 147--151.

\bibitem{BrouwerHaemers} A.~E.~Brouwer, W.~H.~Haemers, \emph{Spectra of Graphs}, Universitext, Springer, 2012.


\bibitem{Chen2022} S.~Chen, S.~Lim, F.~M\'emoli, Z.~Wan, Y.~Wang, Weisfeiler--Lehman meets Gromov--Wasserstein, in \emph{Proc.\ 39th Int.\ Conf.\ on Machine Learning (ICML)}, PMLR, 2022, 3371--3416.

\bibitem{ChowdhuryMemoli2019} S.~Chowdhury, F.~M\'emoli, The Gromov--Wasserstein distance between networks and stable network invariants, \emph{Inf.\ Inference} \textbf{8} (2019), 757--787.

\bibitem{ChowdhuryNeedham2021} S.~Chowdhury, T.~Needham, Generalized spectral clustering via Gromov--Wasserstein learning, in \emph{Proc.\ 24th Int.\ Conf.\ on Artificial Intelligence and Statistics (AISTATS)}, PMLR, 2021, 712--720.

\bibitem{CoifmanLafon} R.~R.~Coifman, S.~Lafon, Diffusion maps, \emph{Appl.\ Comput.\ Harmon.\ Anal.} \textbf{21} (2006), no.~1, 5--30.

\bibitem{Hammond2013} D.~K.~Hammond, Y.~Gur, C.~R.~Johnson, Graph diffusion distance: a difference measure for weighted graphs based on the graph Laplacian exponential kernel, in \emph{IEEE Global Conference on Signal and Information Processing (GlobalSIP)}, 2013, 419--422.

\bibitem{HornJohnson} R.~A.~Horn, C.~R.~Johnson, \emph{Matrix Analysis}, 2nd ed., Cambridge University Press, 2013.

\bibitem{KleinRandic} D.~J.~Klein, M.~Randi\'c, Resistance distance, \emph{J.\ Math.\ Chem.} \textbf{12} (1993), 81--95.

\bibitem{Lafon2004} S.~Lafon, Diffusion maps and geometric harmonics, Ph.D.\ thesis, Yale University, 2004.

\bibitem{Memoli2009} F.~M\'emoli, Spectral Gromov--Wasserstein distances for shape matching, 2009 (IEEE Xplore document 5457690).

\bibitem{Memoli2011} F.~M\'emoli, Gromov--Wasserstein distances and the metric approach to object matching, \emph{Found.\ Comput.\ Math.} \textbf{11} (2011), 417--487.

\bibitem{MemoliACHA} F.~M\'emoli, A spectral notion of Gromov--Wasserstein distance and related methods, \emph{Appl.\ Comput.\ Harmon.\ Anal.} \textbf{30} (2011), no.~3, 363--401.

\bibitem{MemoliNeedham2024} F.~M\'emoli, T.~Needham, Comparison results for Gromov--Wasserstein and Gromov--Monge distances, \emph{ESAIM Control Optim.\ Calc.\ Var.} \textbf{30} (2024), Paper 78.

\bibitem{SahniGonzalez} S.~Sahni, T.~Gonzalez, P-complete approximation problems, \emph{J.\ ACM} \textbf{23} (1976), 555--565.

\bibitem{Schoenberg1935} I.~J.~Schoenberg, Remarks to Maurice Fr\'echet's article ``Sur la d\'efinition axiomatique d'une classe d'espace distanci\'es vectoriellement applicable sur l'espace de Hilbert'', \emph{Ann.\ of Math.} \textbf{36} (1935), 724--732.

\bibitem{Schoenberg1937} I.~J.~Schoenberg, On certain metric spaces arising from Euclidean spaces by a change of metric and their imbedding in Hilbert space, \emph{Ann.\ of Math.\ (2)} \textbf{38} (1937), 787--793.

\bibitem{Schoenberg1938} I.~J.~Schoenberg, Metric spaces and positive definite functions, \emph{Trans.\ Amer.\ Math.\ Soc.} \textbf{44} (1938), no.~3, 522--536.


\bibitem{Sturm2006} K.-T.~Sturm, The space of spaces: curvature bounds and gradient flows on the space of metric measure spaces, \emph{Mem.\ Amer.\ Math.\ Soc.} \textbf{290} (2023).

\bibitem{Tsitsulin2018} A.~Tsitsulin, D.~Mottin, P.~Karras, A.~Bronstein, E.~M\"uller, NetLSD: hearing the shape of a graph, in \emph{Proc.\ 24th ACM SIGKDD Int.\ Conf.\ on Knowledge Discovery \& Data Mining (KDD '18)}, London, 2018.

\bibitem{TsitsulinSGR} A.~Tsitsulin, D.~Mottin, P.~Karras, A.~Bronstein, E.~M\"uller, SGR: self-supervised spectral graph representation learning, KDD '18 Deep Learning Day, London, 2018, arXiv:1811.06237.

\bibitem{vanDamHaemers} E.~R.~van Dam, W.~H.~Haemers, Which graphs are determined by their spectrum?, \emph{Linear Algebra Appl.} \textbf{373} (2003), 241--272.

\bibitem{Vayer} T.~Vayer, A contribution to optimal transport on incomparable spaces, preprint arXiv:2011.04447 (2020).

\bibitem{YoungHouseholder1938} G.~Young, A.~S.~Householder, Discussion of a set of points in terms of their mutual distances, \emph{Psychometrika} \textbf{3} (1938), 19--22.

\bibitem{ResistanceMatrix} J.~Zhou, Z.~Wang, C.~Bu, On the resistance matrix of a graph, \emph{Electron.\ J.\ Combin.} \textbf{23} (2016), no.~1, Paper P1.41.

\end{thebibliography}
\end{document}